\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}

\title[Beyond Morgan's Bound]{Beyond Morgan's Bound: Exact Oscillation-Norm Degrees and Sharp Growth in All Norms}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{pvx6961@autuni.ac.nz}
\date{27 December 2026}
\hypersetup{pdftitle={Beyond Morgan's Bound: Exact Oscillation-Norm Degrees and Sharp Growth in All Norms},pdfauthor={Aran S. Ziegler}}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\ra}{\longrightarrow}

\begin{document}
\begin{abstract}
Morgan asked whether a Steiner point in a shortest network of a real $d$-dimensional normed space has degree at most $2^d$. We give counterexamples with 17 edges in dimension four and 66 edges in dimension six, in the oscillation norm on $\mathbb R^{d+1}/\mathbb R\mathbf 1$, with the centre not prescribed. For the oscillation-norm family the exact maximum nonterminal degree is $\binom{d+2}{\lfloor(d+2)/2\rfloor}-\lfloor(d+2)/2\rfloor$ for $d\ge2$. We characterise shortest stars of arbitrary real directions and lengths in this family, including their degree spectra. We then prove that the largest Steiner-point degree over \emph{all} real $d$-dimensional normed spaces is of sharp order $\Theta(2^d)$: every vertex has degree at most $2^{142}2^d$, and cube stars give the lower bound $2^d$. The arbitrary-norm estimate uses a common flag of quotient widths, shared-network gains, fibre-volume estimates, and a measurable finite roster of tips. Separate explicit bounds improve the estimates in dimensions three through ten. The exact universal coefficient and the unrestricted numerical maxima remain open. The counterexamples, exact oscillation-norm degree formulas, general-order theorem and finite-dimensional ceilings are formalised in Lean 4.
\end{abstract}
\maketitle

\section{Introduction}
Let $X$ be a real finite-dimensional normed space. A Steiner minimal tree (SMT) for a finite set $T\subset X$ of prescribed points, called \emph{terminals}, is a shortest tree containing $T$, measured by the sum of the lengths of its edges in the given norm. It may have additional vertices, called Steiner points. Write $s(X)$ for the largest degree of a nonterminal in such a tree and $v(X)$ for the largest degree at any vertex. These are different extremal problems: requiring a star's centre to be a terminal can prevent a shortening that would be available if the centre were free.

The general-norm question attributed to Morgan (1992) \cite{Morgan92} is stated as Conjecture~5 in Swanepoel \cite[Conjecture~5, arXiv version p.~4]{Swanepoel06}, with references to Morgan's article (p.~42) and book \cite[p.~129]{Morgan98}, and as Conjecture~13 in the later survey \cite[Section~6.2]{Swanepoel18}:
\begin{conjecture}[Morgan, as stated in \cite{Swanepoel06,Swanepoel18}]
For every real $d$-dimensional normed space $X$, $s(X)\le2^d$.
\end{conjecture}
The bound would be sharp in $\ell_\infty^d$. Swanepoel \cite{Swanepoel05} proved an upper bound of order $d^2\log(d)2^d$ over all norms. A more elementary $d2^d$ estimate was obtained in \cite[Theorem~4.1]{ZieglerConger}. The first part of the present work determines exact values in one natural norm family and disproves Morgan's proposed coefficient. In the second part write $S(d)$ and $V(d)$ for the maximal nonterminal and all-vertex degrees over all real norms of dimension $d$. We show that $2^d\le S(d)\le V(d)\le2^{142}2^d$ (Theorem~\ref{thm:global-order}). Morgan's question is the general-norm question, not the separate elliptic-norm question identified as Conger's conjecture in \cite[Conjecture~14]{Swanepoel18}. In the differentiable-norm case the sharp upper bound is $d+1$; see \cite{Swanepoel06,Swanepoel18}. No smoothness is imposed here.

We work in the space $H_d=\mathbb R^{d+1}/\mathbb R\mathbf 1$ with the norm
\begin{equation}\label{eq:norm}
\|[x]\|=\osc(x)=\max_{i}x_i-\min_i x_i.
\end{equation}
This is the norm denoted $M_Z^d$ in \cite{Swanepoel06}, and $H^d$ in \cite{Swanepoel18}; its unit ball is a polar of the difference body of a simplex, up to linear equivalence. In dimension three it has a rhombic dodecahedral unit ball. Let
\[
 k_d=\left\lfloor\frac{d+2}{2}\right\rfloor,\qquad
 C_d=\binom{d+2}{k_d},\qquad M_d=C_d-k_d.
\]
Swanepoel \cite[Theorems~3 and 6]{Swanepoel06} obtained $v(H_d)=C_d$ and a lower bound of $\binom{d+1}{\lfloor(d+1)/2\rfloor}$ for $s(H_d)$ in dimensions $d\ge3$. This yields the order $\Theta(2^d/\sqrt d)$, but the numerical gap between the two values leaves the general bound $2^d$ undecided.

\begin{theorem}\label{thm:main}
For every integer $d\ge2$,
\[
                    s(H_d)=M_d,\qquad v(H_d)=C_d.
\]
Both are attained by stars of unit length. In particular, $s(H_4)=17>16$ and $s(H_6)=66>64$. The prescribed-centre value $C_d$ is the known sharp value; the nonterminal formula resolves the remaining extremal question in this norm.
\end{theorem}
The proof gives the lower bound against \emph{every} competing placed network on the prescribed tips, not merely against other stars, networks of a particular topology, or competitors containing the original centre.

\begin{theorem}\label{thm:spectrum}
If subdivisions of edges are permitted, the positive nonterminal degrees attained by SMTs in $H_d$ are exactly $2,3,\ldots,M_d$ for $d\ge2$. The positive terminal degrees are exactly $1,2,\ldots,C_d$. In dimension one the two maxima are both two.
\end{theorem}
We also prove an exact criterion for arbitrary stars in $H_d$, from the locations of each tip's maximum and minimum coordinates. This criterion extends the compulsory-centre characterisation of \cite[Corollary~22]{Swanepoel06}. Its new feature is an obstruction to a connected directed cut and an exact two-way replacement of real tips by binary directions. The order of the argument is as follows. Sections~2--4 prove the shortest-star criteria without assuming a particular competing topology. Sections~5--6 count the permissible binary families, construct extremisers and pass from stars to arbitrary SMT vertices. Section~7 records the spectra and oscillation-norm growth. Sections~8--12 establish the exact order over all real norms and the finite-dimensional ceilings. Section~13 gives a separate directed necessary condition for free stars, followed by the formal verification.

\section{Norm, networks and binary replacements}
We index coordinates by $J=\{0,1,\ldots,d\}$. Every equivalence class modulo the constant vector has a unique representative with coordinate 0 equal to zero. If $x,y\in H_d$, then
\[
 \|x-y\|=\max_{i,j\in J}\bigl((x_i-x_j)-(y_i-y_j)\bigr).
\]
In particular, for each $i,j$,
\begin{equation}\label{eq:gap}
 (x_i-x_j)-(y_i-y_j)\le\|x-y\|.
\end{equation}
Nonnegativity, homogeneity and the triangle inequality follow from the maximum-minus-minimum expression, and the norm vanishes only on constant vectors. Thus the quotient norm is a genuine real $d$-dimensional norm.

A placed network is a finite collection of undirected edges with endpoints in $H_d$. It spans a finite set $T$ if every cut that separates two terminals also separates the endpoints of some edge. Equivalently, the terminals belong to one connected component (allowing a single isolated terminal when $|T|=1$). Loops and repetitions can be discarded at no increase in cost; repeated placements of abstract vertices can also be identified. Consequently, a lower bound for all such networks is a lower bound for arbitrary finite placed graphs with arbitrary extra vertices.

For a nonempty finite set $F\subset H_d\setminus\{0\}$, its star consists of edges $[0,x]$, $x\in F$, and has length $\sum_{x\in F}\|x\|$. It is \emph{free} if it is shortest among networks spanning $F$, and \emph{required} if shortest among networks spanning $F\cup\{0\}$. The name free refers only to the centre, not to the tips.

For a nonempty proper subset $A\subset J$, let $u_A=[\mathbf 1_A]$, the class of its indicator vector. These are pairwise distinct unit directions; in the representative with zero coordinate 0 one has $(u_A)_i=\mathbf 1_A(i)-\mathbf 1_A(0)$. If $A\subsetneq B$ are nonempty proper sets, $u_B-u_A=u_{B\setminus A}$, hence their distance is one.

Given a real tip $x\ne0$, define
\[
  P_x=\{i:x_i=\max_j x_j\},\qquad
  Q_x=J\setminus\{j:x_j=\min_i x_i\}.
\]
Both are well defined on quotient classes, $\varnothing\ne P_x\subseteq Q_x\subsetneq J$. A binary choice is a simultaneous assignment $x\mapsto A_x$ with $P_x\subseteq A_x\subseteq Q_x$. The choices for different tips may be independent, but the resulting family must be realised together.

\begin{lemma}\label{lem:replacement}
If the star on $F$ is shortest, with either centre convention, every binary choice is injective and gives a shortest binary star with the same convention.
\end{lemma}
\begin{proof}
Fix a choice. For all sufficiently small $t>0$ and every $x\in F$,
\begin{equation}\label{eq:shortspoke}
          \|x-tu_{A_x}\|\le\|x\|-t.
\end{equation}
Indeed, every ordered coordinate difference of $x$ attaining $\|x\|$ has first index in $P_x$ and second outside $Q_x$, so its difference decreases by $t$. Each nonmaximising difference has positive slack; subtracting $t$ times a number in $\{-1,0,1\}$ increases it by at most $t$. Choose $t$ positive so that twice $t$ is no greater than every positive slack in this finite collection, and smaller than the smallest tip norm. This proves the inequality. If a network on the binary tips (and, in the required case, the origin) has length $L$, scale its placements by $t$ and attach each original tip to its scaled replacement. The resulting network has length at most
\[
                        tL+\sum_{x\in F}(\|x\|-t).
\]
Shortestness implies $L\ge |F|$. The star on the distinct binary tips has length precisely their number, which is at most $|F|$. Equality forces both injectivity and shortestness of the binary star.
\end{proof}

\section{The directed contact criterion}
For any family $F$ of distinct nonzero real tips introduce an arrow
\[
                          a\ra b\quad\Longleftrightarrow\quad P_a\subseteq Q_b.
\]
All loops are included. Let condition (R) mean that there are no $a,b,c,e\in F$ with $\{a,b\}\cap\{c,e\}=\varnothing$ and all four arrows
\begin{equation}\label{eq:rectangle}
               a\ra b,\qquad c\ra e,\qquad a\ra e,\qquad c\ra b .
\end{equation}
Equality within either of the two pairs is permitted. For a two-colouring of $F$ (colours 1 and 0), retain only arrows from colour 1 to colour 0 and forget their orientation. Condition (D) means that no such retained graph is connected on all of $F$. A singleton is connected by convention.

\begin{theorem}\label{thm:criterion}
The required star on $F$ is shortest exactly when (R) holds. The free star is shortest exactly when both (R) and (D) hold.
\end{theorem}
In the binary case, (R) forbids a strict three-element chain and a two-by-two strict containment, and (D) is equivalent, under (R), to disconnectedness of the undirected comparability graph. We establish the general criterion directly.

\subsection{Necessity}
First let the tips be binary. Condition (R) is then an obstruction involving two disjoint endpoint sets of nested intervals $[A,B]$ and $[C,E]$ for which $A\subseteq B$, $C\subseteq E$, and $A\cup C\subseteq B\cap E$. A singleton interval is allowed. Put $H=A\cup C$. From $u_H/2$, join the midpoint $(u_A+u_B)/2$, and from there join both tips. The first edge has length at most $1/2$, since $\mathbf 1_A+\mathbf 1_B-\mathbf 1_H$ takes values in $\{0,1\}$, and the other two each have length at most $1/2$. A two-tip interval thus costs at most $3/2$ instead of two; a singleton costs at most $1/2$ instead of one. The same holds for $[C,E]$. Connecting $u_H/2$ to zero costs at most $1/2$. The two intervals together save at least $1$ before this connection, so the required star is not shortest. All other spokes may be retained. If the binary comparability graph is connected, a spanning tree of its unit-length comparison edges connects the tips at cost $|F|-1$, shorter than the free star. Finally, the rectangle condition excludes every strict three-chain (take the interval from the smallest to the largest and the middle singleton). There is no vertex having both a strict predecessor and a strict successor. Thus on the binary comparability graph all edges can be directed from the lower tips to the upper tips by a single two-colouring. This proves the binary equivalence of (D) and disconnectedness under (R).

For general tips, suppose \eqref{eq:rectangle} holds. Set $H=P_a\cup P_c$. Choose $P_x$ for the lower labels $a,c$ and $Q_x$ for the upper labels $b,e$; if a label plays both roles choose $H$ for it. These are admissible since $H\subseteq Q_b\cap Q_e$. Choose any admissible set for the other tips. The four containments of binary labels all hold in this one assignment. Either a collision occurs, or the binary star has the rectangle obstruction. Lemma~\ref{lem:replacement} rules out shortestness under either centre convention. Similarly, a connected directed cut gives a binary assignment by choosing $P_x$ on colour 1 and $Q_x$ on colour 0. Each retained arrow becomes a containment, so either labels collide or a connected comparability graph is obtained. The free-star lower bound is violated. This proves necessity.

\subsection{Deficits and rooted pieces}
For sufficiency we use only coordinate differences and the actual competing network. Discard edges not needed to connect the terminals, choose a spanning tree of their component, and root it at a prescribed terminal (or, for the required case, at zero). Decompose it by successively joining rooted subtrees at a common root and moving a root across an edge. Mark each original tip exactly once, even if intermediate subtrees visit the same site. Thus a piece with marked tips $S\subseteq F$, root $x$ and length $L$ has deficit
\[
                             p=\sum_{a\in S}\|a\|-L.
\]
Moving a root from $x$ to $y$ reduces its deficit by $\|x-y\|$. Gluing disjoint marked pieces at a common root adds their deficits, even if the underlying vertex sets overlap. This description also covers trees whose root is a terminal not at a leaf: start with the marked singleton at the terminal and glue the incident pieces. It is valid against any finite placed graph because selecting a spanning tree never increases length.

Call a pair $(a,b)$ of marked tips a \emph{carrier} of $p$ at $x$ if
\begin{equation}\label{eq:carrier}
              x_i-x_j\ge p\quad (i\in P_a,\;j\notin Q_b).
\end{equation}
If $a\not\ra b$, some index lies in $P_a\setminus Q_b$ and using it for both $i,j$ gives $p\le0$. A carrier persists after moving the root if its threshold is reduced by the edge length, by \eqref{eq:gap}; it also persists when the threshold is weakened. The key addition rule is
\begin{equation}\label{eq:splice}
 \text{if $(a,b)$ carries $p$, $(c,e)$ carries $q$, and $c\not\ra b$, then $(a,e)$ carries $p+q$.}
\end{equation}
Choose an index $h\in P_c\setminus Q_b$. For every $i\in P_a,j\notin Q_e$, add $x_i-x_h\ge p$ and $x_h-x_j\ge q$.

A \emph{link} $(S,a,b)$ is a singleton $S=\{a\}$ with $a=b$, or a connected directed cut on $S$ in which $a$ has colour 1, $b$ has colour 0 and $a\ra b$. A singleton may take either colour when it is joined to another link. Two disjoint links may be joined by an arrow from a source endpoint of one to a sink endpoint of the other; the resulting cut remains connected and has the indicated source and sink. Links that overlap at exactly one endpoint may be glued if the common point has the same role in both links. These facts follow by taking the union of the two colourings and, where necessary, adding the joining arrow. The retained graphs are connected on their marked sets, so their union is connected.

A piece with marked set $S$, root $x$ and deficit $p$ has one of three statuses:
\begin{enumerate}
\item Empty: $S=\varnothing$, $p\le0$.
\item Live: there is a link $(S,a,b)$ and $(a,b)$ carries $p$.
\item Neutral: $p\le0$, and for every external arrow $i\ra j$ with $i,j\in F\setminus S$, there is a carrier $(a,b)$ of $p$ from $S$ and one of these three replies:
\[
\begin{array}{c|l}
\text{open}& a\not\ra j,\quad i\not\ra b,\\
\text{left}& i\not\ra b,\quad (S\cup\{j\},a,j)\text{ is a link},\\
\text{right}&a\not\ra j,\quad(S\cup\{i\},i,b)\text{ is a link}.
\end{array}
\]
\end{enumerate}
In particular a left reply includes $a\ra j$ and a right reply includes $i\ra b$. These replies retain the availability of a joint cut, not just existence of individually admissible arrows. We prove that (R) guarantees the status invariant for every rooted piece.

\subsection{The merge argument}
A single marked tip at its own root is live: the pair $(a,a)$ carries $\|a\|$ because $P_a$ and $J\setminus Q_a$ are the extreme coordinate sets. An unmarked singleton is empty. Moving the root preserves every status by \eqref{eq:gap}. Gluing an empty piece only weakens the other piece's threshold. It remains to prove the three nonempty merge cases with disjoint marked sets $S,T$, deficits $p,q$ and a common root $x$. We use (R) in the following form: given arrows $a\ra b$ and $c\ra e$ with disjoint endpoint pairs, at least one of $a\ra e,c\ra b$ is absent.

\paragraph{Two live pieces.}
Let their carriers and links be $(a,b)$ and $(c,e)$. At most one of $a\ra e$ and $c\ra b$ holds. If $a\ra e$ holds, splice across the missing arrow $c\not\ra b$ by \eqref{eq:splice}; the carrier $(a,e)$ and the joined link give a live piece. The case $c\ra b$ is symmetric.

If neither cross-arrow holds, both crossed pairs $(a,e),(c,b)$ carry $p+q$ and have no corresponding arrow, so $p+q\le0$. Consider an external arrow $i\ra j$. By (R), $a\ra j$ excludes $i\ra b$, and $c\ra j$ excludes $i\ra e$. If $a\ra j$ and $c\ra j$ both hold, glue the two links at the shared new sink $j$ and use $(a,e)$ to give a left reply. If only $a\ra j$ holds, $(c,b)$ is open. If only $c\ra j$ holds, $(a,e)$ is open. If neither holds, the same reasoning with sources applies: both $i\ra b$ and $i\ra e$ give a right reply using $(c,b)$ (or $(a,e)$ with the corresponding other endpoint); exactly one gives the crossed pair with its opposite sink as an open reply; neither gives either pair as an open reply. Thus the result is neutral.

\paragraph{Two neutral pieces.}
Both deficits are nonpositive. For any external arrow $i\ra j$, take replies from each piece with carriers $(a,b)$ and $(c,e)$. If either is open, weaken its threshold to $p+q$. If both are left replies, glue their links at the shared sink $j$ and use the first carrier with weakened threshold. If both are right replies, glue at the shared source $i$ and likewise weaken the first carrier. For opposite replies suppose the first is left and the second right. Then $a\ra j$, $i\ra e$, $i\not\ra b$, $c\not\ra j$. Condition (R) applied to the disjoint contacts $i\ra j$ and $a\ra e$ precludes the latter: otherwise the cross-arrows $i\ra e$ and $a\ra j$ would both be present. Splicing across $a\not\ra e$ gives carrier $(c,b)$ of $p+q$; it is open because $c\not\ra j$ and $i\not\ra b$. The other order is symmetric. This proves neutrality.

\paragraph{One live and one neutral piece.}
Let $(S,u,v)$ be a live link and carrier for $p$, and $T$ neutral with deficit $q$. Ask $T$ for a reply to the external arrow $u\ra v$. If the reply is left with pair $(a,b)$, then $u\not\ra b$ and the link $(T\cup\{v\},a,v)$ glues to the live link at $v$. Splicing gives $(a,v)$ carrying $p+q$. A right reply gives $(u,b)$ in the same way, gluing at $u$. If instead the reply is open, both $a\not\ra v$ and $u\not\ra b$ hold. Splicing gives $(u,b)$ carrying $p+q$ with no arrow, so $p+q\le0$.

We verify neutrality of the last outcome. Given an external arrow $i\ra j$, at most one of $u\ra j$ and $i\ra v$ holds, by (R). If neither holds, $(u,v)$ is open with threshold weakened from $p$ to $p+q$. Suppose $u\ra j$ holds, so $i\not\ra v$. Ask $T$ anew, now about $u\ra j$. If its reply has carrier $(c,e)$ and is open, $c\not\ra j$ and $u\not\ra e$; splice across $u\not\ra e$ to obtain $(c,v)$ carrying $p+q$, which is open for $i\ra j$. If its reply is left, its link on $T\cup\{j\}$ glues at $j$ to the live link enlarged by the arrow $u\ra j$. If its reply is right, its link on $T\cup\{u\}$ glues at $u$ to that same enlarged link. In each of the last two cases the resulting link on $S\cup T\cup\{j\}$ has endpoints $u,j$, while the original $(u,v)$ still carries the weakened threshold and $i\not\ra v$. This is a left reply. The case $i\ra v$ is symmetric: query $T$ at $i\ra v$; an open reply splices to $(u,e)$ open for $i\ra j$, while either attached reply gives a right reply. Thus the piece is neutral.

The argument also covers singleton live links: a singleton is assigned the required source or sink role when adjoining the first additional vertex, and no inconsistent role is demanded at a shared endpoint. All applications of (R) are between disjoint marked endpoint pairs, including external endpoints. This completes the induction.

\subsection{Completion at the root}
If the centre is required, root the competitor at zero. An empty or neutral status has nonpositive deficit. In a live status any carrier difference at zero is zero, and its index sets are nonempty. Hence again $p\le0$. The length of the competitor is at least the star length.

If the centre is free, a live status on all of $F$ implies a connected directed cut, forbidden by (D). The remaining statuses have nonpositive deficit. Since the competitor was arbitrary, the star is shortest. This proves Theorem~\ref{thm:criterion}.

\begin{example}
In $H_3$ take zero-coordinate representatives with the remaining three coordinates
\[
                x=(1,0,0),\quad y=(1/2,1,0),\quad z=(0,1,1).
\]
The only nonloop arrows are $x\ra y$ and $y\ra z$. The local rectangle is absent. A directed cut cannot retain both arrows because $y$ cannot be both a source and a sink, and no single edge connects the three vertices. The free star is therefore shortest. Merely forgetting the directions in the original contact graph would give the wrong conclusion.
\end{example}

\section{Complete binary replacement}
\begin{corollary}\label{cor:iff}
A star on distinct nonzero real tips is shortest, with either centre convention, if and only if every binary choice is injective and the resulting binary star is shortest with that convention.
\end{corollary}
\begin{proof}
The forward implication is Lemma~\ref{lem:replacement}. For the converse, a rectangle or, in the free case, a connected directed cut produces one simultaneous choice with a collision or a nonshortest binary star, as in the necessity proof of Theorem~\ref{thm:criterion}. Hence the assumed condition implies (R) and, when needed, (D), and the theorem applies.
\end{proof}
It follows that length and intermediate coordinate values do not enter the criterion except through their extreme-coordinate sets. For binary tips condition (R) is precisely the absence of two intersecting nested intervals with disjoint endpoint sets. Equivalently there is no strict three-chain or two-by-two strict containment: if one interval is a singleton we obtain a strict three-chain, and otherwise the four distinct endpoints form a two-by-two containment. Two singleton intervals cannot intersect unless their endpoints are equal. A binary family is free exactly when it satisfies this condition and its comparability graph is disconnected.

\section{Counting the admissible families}
We next prove the two extremal bounds. The required-centre upper bound follows from a standard two-level antichain argument; the free-centre bound requires the loss of at least $k_d$ sets. A proof of the loss is included to make the constant explicit, using the fragment method (compare Wang and Zhang \cite{WangZhang}). The related literature on antichain spectra includes \cite{GriggsEtAl}.

\subsection{A finite intersection--union argument}
Let $\mathcal L,\mathcal R$ be two families on an $n$-element set, invariant under coordinate transpositions. A pair $X\subseteq\mathcal L,Y\subseteq\mathcal R$ is feasible if $X$ is nonempty and each cross-pair satisfies a fixed transposition-invariant relation. We either allow $Y$ empty or require it nonempty; in the latter case assume that every feasible pair has a feasible counterpart with the sizes of the sides interchanged.

\begin{lemma}\label{lem:block}
Among feasible pairs choose one maximizing $|X|+|Y|$, and among maximizers minimizing $|X|$. For every coordinate transposition $\tau$, if $X\cap\tau X\ne\varnothing$ then $\tau X=X$. Either $X$ is invariant under every transposition, or any two of its members are equal or complementary.
\end{lemma}
\begin{proof}
Write $X'=\tau X,Y'=\tau Y$. When $X\cap X'$ is nonempty the first pair $(X\cap X',Y\cup Y')$ is feasible by the cross-condition. If $Y$ must be nonempty then $|X|\le|Y|$ by the size-interchange assumption and minimality of $|X|$. If $Y\cap Y'$ were empty, the first pair would have sum $|X\cap X'|+2|Y|>|X|+|Y|$, a contradiction. Thus the second pair $(X\cup X',Y\cap Y')$ is feasible as well (also when empty $Y$ is allowed). The sums of their sizes add to twice the optimal sum by inclusion--exclusion. Both equal the optimum, and minimality of $|X|$ yields $|X\cap X'|\ge |X|$, so $X=X'$.

Suppose some transposition $(i,j)$ does not preserve $X$. No member of $X$ is fixed by it, or the first part of the lemma would give invariance. Hence every member contains exactly one of $i,j$. Fix $A\in X$. For each coordinate $t\notin\{i,j\}$, either its membership in $A$ agrees with that of $i$, or with that of $j$. The corresponding swap $(i,t)$ or $(j,t)$ fixes $A$ and hence preserves $X$. In every other member $B\in X$, membership of $t$ must therefore agree with membership of the corresponding coordinate: otherwise the swapped $B$ would contain both or neither of $i,j$. Membership of all coordinates of $B$ is thus completely determined by the membership of $i$. Hence $B=A$ or $B=J\setminus A$, proving the claim. If all transpositions preserve $X$, it contains the entire rank of each member since transpositions act transitively on subsets of fixed cardinality.
\end{proof}

\subsection{Loss away from a middle level}
Let $\binom{[n]}r$ denote the rank of $r$-subsets.
\begin{lemma}\label{lem:crossloss}
If $n\ge 2$ and $2r+1\le n$, $X\subseteq\binom{[n]}r$ is nonempty and $Y\subseteq\binom{[n]}{r+1}$ has no member containing an element of $X$, then
\[
        |X|+|Y|+\lfloor n/2\rfloor\le\binom n{r+1},
\]
provided $Y$ is nonempty when $n=2r+1$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:block} to cross-noncontainment; when $n=2r+1$, complementing and exchanging the sides gives the required size-interchange symmetry. A maximizing first side is either the full lower rank or a singleton: two complementary $r$-sets cannot exist since $2r<n$. In the singleton case at least $n-r$ upper sets are excluded (the one-element extensions of the singleton), so the loss relative to the upper rank is at least $n-r-1\ge\lfloor n/2\rfloor$. For the full lower rank, $Y$ is empty, so $n\ge2r+2$. The difference of rank sizes is
\[
 \binom n{r+1}-\binom nr=\frac{n-2r-1}{r+1}\binom nr.
\]
For $r=0$ this is $n-1\ge\lfloor n/2\rfloor$ (here $n\ge2$). For $r\ge1$, $n\ge2r+2$ implies $\binom nr\ge n$ and $r+1\le n/2$. More precisely, when $r\ge2$, $\binom nr\ge\binom n2$ and $\binom n2/(r+1)\ge n-1$, and when $r=1$ the difference is $n(n-3)/2\ge\lfloor n/2\rfloor$ for $n\ge4$. The claimed loss holds in every case.
\end{proof}
\begin{lemma}\label{lem:antiloss}
An antichain on $n\ge2$ symbols has at most $C=\binom n{\lfloor n/2\rfloor}$ members. Unless all its members lie in a single middle rank, it has at most $C-\lfloor n/2\rfloor$ members.
\end{lemma}
\begin{proof}
Let $k=\lfloor n/2\rfloor$. If the minimum occupied rank is $r<k$, replace all members in that rank by their upper shadow in rank $r+1$. The remaining antichain members do not contain a shadow element (otherwise they contained an original member); since their sizes are at least $r+1$, they cannot be strictly contained in a shadow element either. The replacement is therefore an antichain. Taking $X$ to be the original bottom rank and $Y$ the complement of its upper shadow, Lemma~\ref{lem:crossloss} shows that the new antichain is larger by at least $k$. If an occupied rank is above $n-k$, complement the entire family and apply this argument. In the remaining case all occupied ranks are middle ranks. When $n$ is odd and both occur, apply Lemma~\ref{lem:crossloss} directly to the two nonempty ranks and compare with one full middle rank. It follows that a largest antichain is a single middle rank, proving the usual bound; the same three cases give the stated loss for every antichain not confined to such a rank.
\end{proof}

\subsection{Disconnecting two adjacent ranks}
\begin{lemma}\label{lem:separator}
Let $r\ge1$, $r+1\le n$. If a family $F$ in the union of the $r$- and $(r+1)$-ranks has disconnected comparability graph, then
\[
       |F|+\min(n-r,r+1)\le\binom nr+\binom n{r+1}.
\]
\end{lemma}
\begin{proof}
Partition the family into two nonempty parts $X,Y$ with no cross-comparabilities. Apply Lemma~\ref{lem:block} to both ambient families equal to the union of the ranks, with cross-incomparability as the relation. The first side in a maximizing pair cannot contain two strictly comparable sets. Indeed, if stable under transpositions it would contain both entire ranks and leave no possible $Y$; if not stable, its two comparable nonempty sets could be neither equal nor complementary, contrary to the lemma. Hence $X$ is an antichain. Take any $A\in X$. Every proper neighbour in the rank graph (the one-element extensions if $|A|=r$, or the one-element deletions if $|A|=r+1$) is excluded both from $X$, by the antichain property, and from $Y$, by the separation property. There are at least $\min(n-r,r+1)$ such neighbours. This proves the bound for a maximizing pair, hence for the original family.
\end{proof}

\subsection{The upper bound for free stars}
Let $F$ now be a binary family on $d+1$ symbols satisfying (R), with disconnected comparability graph if its centre is free. Because (R) forbids three-chains, add one new symbol to each nonmaximal element under containment, and keep maximal elements unchanged. This produces an antichain on $d+2$ symbols: a strict containment after adding the symbol would require either two comparable nonmaximal elements (which yield a three-chain), two comparable maximal elements, or a maximal element strictly contained in an original nonmaximal element, all impossible. A nonmaximal image cannot be contained in a maximal image since the former contains the new symbol.

By Lemma~\ref{lem:antiloss}, the cardinality is at most $C_d$ in all cases, and at most $C_d-k_d$ unless the lifted antichain lies in a single middle rank $s$. In the exceptional case all original sets lie at ranks $s-1,s$ on $d+1$ symbols. For $d\ge2$, $s-1\ge1$. Disconnectedness and Lemma~\ref{lem:separator} give
\[
 |F|+\min(d+2-s,s)\le
                  \binom{d+1}{s-1}+\binom{d+1}{s}
                  =\binom{d+2}{s}.
\]
A middle rank $s$ satisfies $\min(d+2-s,s)=k_d$ and the right side is $C_d$. Thus every free binary family has size at most $M_d$. Lemma~\ref{lem:replacement} transfers both bounds to arbitrary real directions and lengths.

\section{Attainment and Steiner vertices}
For $d\ge2$, let $n=d+1$, $r=\lfloor n/2\rfloor$ and fix an $r$-set $W\subset J$. Consider
\begin{equation}\label{eq:family}
 \mathcal F_W=\binom Jr\;\cup\;
           \{B\in\binom J{r+1}:W\not\subseteq B\}.
\end{equation}
All sets are nonempty and proper. There is no three-chain. No two distinct $r$-sets have two distinct common $(r+1)$-supersets, since their union has size at least $r+1$ and such a superset must equal the union. Hence (R) holds. The vertex $W$ is isolated in the comparability graph and there is at least one other member, so (D) holds. Therefore the star on the unit directions $u_A$ for $A\in\mathcal F_W$ is free, by Theorem~\ref{thm:criterion}. Its size is
\[
      \binom nr+\binom n{r+1}-(n-r)
      =\binom{d+2}{k_d}-k_d.
\]
Including all of the $(r+1)$-sets instead yields a required star of size $C_d$ by the same rectangle calculation.

\begin{example}[Dimension four]\label{ex:four}
Use $J=\{0,1,2,3,4\}$ and $W=\{0,1\}$. Take all ten two-element subsets and the seven three-element subsets not containing $W$. Excluded triples are $012$, $013$, $014$. To see the comparison graph explicitly, list each retained triple with its three pair neighbours:
\[
\begin{array}{c|ccccccc}
\text{triple}&023&024&034&123&124&134&234\\
\hline
\text{pair}&02&02&03&12&12&13&23\\
           &03&04&04&13&14&14&24\\
           &23&24&34&23&24&34&34
\end{array}
\]
The ten pairs and seven triples give 17 distinct unit spokes, with the pair $01$ isolated in the comparison graph. Thus every network spanning just these 17 sites has length at least 17. The centre is not a site, because each site is a nonzero unit vector. The star of length 17 attains the lower bound, and its central degree exceeds $2^4=16$.
\end{example}
\begin{example}[Dimension six]
Use $J=\{0,1,\ldots,6\}$ and $W=\{0,1,2\}$. There are 35 triples and 35 quadruples; exactly four quadruples contain $W$. The 66 remaining sites have a shortest free unit star, with nonterminal degree $66>64$. Both examples are extremal by the preceding upper bound.
\end{example}

These examples are shortest trees, not merely minima among stars: the arbitrary competitor lower bound in the criterion is essential. We now justify the passage from a shortest star to arbitrary vertices of shortest networks.

\begin{lemma}\label{lem:local}
Let $G$ be a shortest network for prescribed terminals $T$ in $H_d$. For any vertex $x$ of positive degree in $G$, translate its distinct incident neighbours by $-x$ to form a set $L$. The corresponding star is shortest with the required-centre convention if $x\in T$, and with the free-centre convention otherwise.
\end{lemma}
\begin{proof}
If a shorter star competitor existed, translate it back and remove the edges incident to $x$ from $G$. Adjoin the competitor, which connects all former neighbours of $x$ and also connects $x$ itself if $x\in T$. The resulting network still connects $T$: in any path that originally passed through $x$, the two incident neighbours may now be connected through the competitor; a path ending at $x$ when $x$ is a terminal can likewise be replaced. Equivalently, any cut constant on the new edges can be extended to a cut constant on the original edges by giving $x$ the common side of its former neighbours; if $x$ is prescribed, its membership already agrees. The incident-edge cost is at least $\sum_{y\in L}\|y\|$, and the new cost is strictly smaller. This contradicts shortestness. Distinct neighbours are counted once, ignoring loops and duplicated edges; these are precisely the incident edges of a geometric tree.
\end{proof}
The upper star bounds apply at each nonterminal or terminal, respectively. The attained stars are actual shortest networks, so they prove Theorem~\ref{thm:main}. Any abstract competitor with repeated placements can be projected to its geometric edge set without increasing cost and still spans the required sites, since cuts pull back along the placement map.

\section{Spectra and growth}
Deleting any tips from a shortest required star preserves shortestness: otherwise append the deleted spokes to a shorter required network for the remaining tips. The same proof using the free star would require its centre in the shorter competitor, which is not necessarily present. Instead use the binary criterion: retain two tips from different comparability components of $\mathcal F_W$, and then any additional tips up to the desired count. The subfamily still obeys (R), and it is disconnected because the two original components have no comparison edges. Hence every free degree from two to $M_d$ is attained. A positive degree-one nonterminal is impossible: a star with its only tip as terminal can be shortened to the singleton tip, and Lemma~\ref{lem:local} applies. A required degree-one star is shortest by the triangle inequality. On the line no shortest tree can have more than two distinct incident neighbours: if two are on the same side of a vertex, replacing the two incident edges by the interval reaching the farther one through the nearer shortens the network. Two opposite unit spokes are shortest and attain both caps. This proves Theorem~\ref{thm:spectrum}.

The first values of the two maxima illustrate the finite-dimensional difference:
\[
\begin{array}{c|rrrrrrr}
d&1&2&3&4&5&6&7\\ \hline
s(H_d)&2&4&8&17&32&66&122\\
v(H_d)&2&6&10&20&35&70&126\\
2^d&2&4&8&16&32&64&128
\end{array}
\]
For $d\ge7$, $C_d<2^d$: it holds at $d=7$, and Pascal's identity implies $C_{d+1}\le2C_d$. Inspection of the first six dimensions now shows that Morgan's bound is exceeded in this family precisely at $d=4,6$. The largest ratio $s(H_d)/2^d$ is $17/16$, attained only at $d=4$. In particular this result does not give a growing ratio over the cube bound or a new exponential base.

By the middle binomial coefficient estimate, as $d\to\infty$,
\[
 C_d\sim4\sqrt{\frac{2}{\pi}}\frac{2^d}{\sqrt d},
 \qquad M_d\sim C_d.
\]
The order was known from the previous lower and upper estimates; the leading constant and exact finite difference follow from the new formula. Effective versions, formalised without an asymptotic approximation, are
\begin{equation}\label{eq:growth}
 4^d\le (2d+5)M_d^2,\qquad (d+3)M_d^2\le32\,4^d .
\end{equation}
For completeness, let $b_n=\binom n{\lfloor n/2\rfloor}$. The elementary central-coefficient bounds
\[
           4^n\le4(2n+1)b_n^2,
           \qquad (n+1)b_n^2\le2\,4^n
\]
follow from the sharper even-rank inequalities
\[
 (r+1)b_{2r}^2\le16^r\le(4r+1)b_{2r}^2.
\]
At $r=0$ both are equalities. The recurrence
$(r+1)b_{2r+2}=(4r+2)b_{2r}$ propagates the first inequality because
$(r+2)(4r+2)^2\le16(r+1)^3$ (the difference is $12r+8$), and the second because $(4r+5)(4r+2)^2\ge16(4r+1)(r+1)^2$ (the difference is four). For even $n=2r$ these immediately imply the two bounds on $b_n$. For odd $n=2r+1$, use $b_{2r}\le b_{2r+1}\le2b_{2r}$: the first desired displayed bound follows from $4\,16^r\le4(4r+1)b_{2r}^2$ and $4r+1\le2n+1$, while
$(2r+2)b_{2r+1}^2\le8(r+1)b_{2r}^2\le8\,16^r$, which gives the second. For $n=d+2$, $C_d\ge d+2$ and $M_d\ge C_d/2$; the displayed bounds give \eqref{eq:growth}. In particular $M_d/C_d\to1$ and $M_d/2^d\to0$. These growth conclusions concern $H_d$, not all normed spaces.

\section{Upper bounds in arbitrary norms}\label{sec:ambient}
The exact oscillation-norm theorem does not determine the largest degree over all norms. We next give a dimension-uniform bound, without any polyhedral or smoothness assumption. Define
\[
 S(d)=\max_{\dim X=d}s(X),\qquad V(d)=\max_{\dim X=d}v(X),
\]
where the maxima range over all real normed spaces of dimension \(d\). Initially these may be understood as suprema.
\begin{theorem}\label{thm:global-order}
For every \(d\ge2\),
\[
 2^d\le S(d)\le V(d)\le 2^{142}2^d.
\]
In particular \(S(d),V(d)=\Theta(2^d)\). Both maxima exist as attained integers. With the convention that an extra vertex may subdivide an edge, this result holds also for \(d=1\).
\end{theorem}
The bound is of the sharp order, not a sharp numerical coefficient. For moderate dimensions the following separate finite estimate is much stronger.

\begin{theorem}\label{thm:finite-estimates}
Every vertex of every Steiner minimal tree in any real \(d\)-dimensional normed space has degree at most the number in the second row:
\[
\begin{array}{c|rrrrrrrr}
d&3&4&5&6&7&8&9&10\\\hline
\text{upper bound}&19&49&119&277&629&1403&3089&6736.
\end{array}
\]
Consequently \(17\le S(4)\le49\) and \(66\le S(6)\le277\), while \(20\le V(4)\le49\) and \(70\le V(6)\le277\).
\end{theorem}
For example, the four-dimensional lower bound comes from the free-centre star of Theorem~\ref{thm:main}, not from the known twenty-ray required-centre star. Our proof of the uniform order uses many potential hubs in a common nested geometry; it cannot be replaced by the one-hub bound, which loses a factor of \(d\).

\subsection{A connected-network gain inequality}
Let \(K\) be the closed unit ball of the norm under consideration and let \(u_1,\ldots,u_n\) be the distinct normalized incident directions at a vertex of a globally shortest finite network. The local comparison that we need is the following required-centre inequality: for every subset \(I\subseteq[n]\), a finite network joining \(0\) and the tips \(u_i\), \(i\in I\), has length at least \(|I|\). Indeed, translate the original vertex to zero. If some normalized substar could be shortened while keeping its centre connected, scale the competing network by a common positive factor no greater than the lengths of all the affected incident edges. Append the remaining straight portions of those edges and preserve all other edges. This would shorten the original network. Two distinct neighbours on the same positive ray would also allow one of the overlapping edges to be deleted or shortened, so the normalized tips are distinct. No claim of downward closure for stars with an optional centre is used here.

For any unit tip \(u_i\) and potential hub \(y\), set
\[
   g_i(y)=2\bigl(1-\|u_i-y/2\|\bigr).
\]
If a finite network through the origin of length \(\ell\) contains a point \(y_i\) for each \(i\in I\), then
\begin{equation}\label{eq:hubgain}
                  \sum_{i\in I}g_i(y_i)\le\ell.
\end{equation}
Scale the network by \(1/2\) and join \(y_i/2\) to \(u_i\). The resulting competitor has length at most \(\ell/2+\sum_i\|u_i-y_i/2\|\). The required-centre inequality proves \eqref{eq:hubgain}. In particular the hubs need not minimize any one-edge problem independently: the cost of connecting them is part of the same budget. A gain which is nonpositive can always be omitted.

\subsection{One hub, roofs and lenses}
All volumes below are Lebesgue volumes in linear coordinates, with the same normalization when compared. Put \(B=\operatorname{vol}_d K\) and \(L_i=K\cap(K+u_i)\). For a compact set \(C\) and anchor \(a\in C\), the roof height \(h_{C,a}(x)\) is the one-dimensional measure of those \(t\in[0,1]\) for which \(x=(1-t)a+tz\) for some \(z\in C\). It is measurable by Fubini applied to the compact roof set of pairs \((x,t)\). For convex \(C\) it vanishes outside \(C\); whenever it is positive, the least feasible \(t\) exists by compactness and \(h_{C,a}(x)\le1-t\). A horizontal slice at height \(t\) has volume \(t^d\operatorname{vol}_d C\), whence
\begin{equation}\label{eq:roof}
 \int h_{C,a}(x)\,dx=\frac{\operatorname{vol}_d C}{d+1}.
\end{equation}
If \(x=(1-t)u_i+tz\) with \(z\in L_i\), then
\[
 \|u_i-x/2\|\le\frac12\|u_i\|+\frac t2\|z-u_i\|\le\frac{1+t}2.
\]
Thus \(h_{L_i,u_i}(x)\le \max(0,g_i(x))\). For \(C=K,a=0\), the corresponding roof height is \(1-\|x\|\) on \(K\), including the endpoints. Applying \eqref{eq:hubgain} to the single hub \(x\in K\) joined to zero gives
\[
 h_{K,0}(x)+\sum_i h_{L_i,u_i}(x)\le1.
\]
Integrate, using \eqref{eq:roof}, to obtain
\begin{equation}\label{eq:lensbudget}
                   \sum_i\operatorname{vol}_d L_i\le d B .
\end{equation}
The translate \((u_i+K)/2\) lies in \(L_i\), by symmetry and convexity of \(K\). Hence \(\operatorname{vol}_d L_i\ge 2^{-d}B\) and \(n\le d2^d\). This gives the earlier elementary bound even for a required-centre vertex.

\subsection{The finite-scale exclusion}
Fix one index, say \(j\), choose linear coordinates in which \(u_j\) is the last coordinate vector, and let \(P\) be the projection of \(K\) onto the first \(m=d-1\) coordinates. Write \(b=\operatorname{vol}_m P\), \(a=\operatorname{vol}_d L_j\), using the product measure in these coordinates also for \(B\) in what follows. Over \(y\in P\), the fibre of \(K\) is a compact interval \([l,h]\) of length \(w=h-l\). Its intersection with its translate by one has length \((w-1)_+\).

For every other tip \(u_i\) with projected coordinate \(q_i\), form the roof over \((q_i+P)/2\) with anchor \(q_i\). For any height witness \(y=(1-t)q_i+t(q_i+z)/2\), choose a lift \(Z\in K\) of \(z\in P\). The point \(x=(1-t/2)u_i+(t/2)Z\) belongs to the fibre at \(y\), and \(g_i(x)\ge1-t\) by the triangle inequality. Hence the projected roof height is served by some point of that full fibre. For the parallel tip \(u_j\), if \(w>1\) the upper endpoint of the fibre has gain at least \(w-1\): it equals the lower endpoint plus \(w u_j\), with \(w\le2\), and
\[
 \|u_j-x_{\rm upper}/2\|
 \le 1-w/2+\|x_{\rm lower}\|/2\le(3-w)/2.
\]
The connected network consisting of the whole fibre interval and a segment from zero into the fibre can serve all these hits. Its connecting segment can have length at most \(1-h_{P,0}(y)\), by lifting a minimal-height witness for the zero-anchored roof. Thus at each \(y\in P\) the sum of the \(n-1\) projected roof heights, the parallel-lens fibre length and the zero roof height is at most \(1+w\), by \eqref{eq:hubgain}. Fubini and \eqref{eq:roof} in dimension \(m\) give
\[
  \frac{b}{d}+a+\frac{(n-1)2^{-m}b}{d}\le b+B.
\]
If \(n\ge N\), then setting \(A=(N-1)2^{-m}-m\) yields
\begin{equation}\label{eq:extrusion-pay}
                    A b+d a\le d B.
\end{equation}
For \(1/2\le r\le1\), the inclusion
\[
 (1-r)u_j+\bigl(rK\cap(rK+(2r-1)u_j)\bigr)
                 \subseteq K\cap(K+u_j)
\]
follows by forming convex combinations with \(u_j\) and \(-u_j\), respectively. The union of a convex body with its translate along \(u_j\) is contained in its extrusion by the translating segment. Fubini in the same line coordinates shows that extrusion of \(rK\) by \((2r-1)u_j\) adds exactly \((2r-1)r^m b\) of volume. Comparing the intersection and union therefore gives
\begin{equation}\label{eq:lens-lower}
           r^d B-qb\le a,\qquad q=(2r-1)r^m.
\end{equation}
Suppose that \(A-dq>0\) and
\begin{equation}\label{eq:scalar-exclusion}
 N(Ar^d-dq)> d(A-dq).
\end{equation}
Here \(q\ge0\) and \(A>0\). Multiply \eqref{eq:lens-lower} by \(A\) and use \eqref{eq:extrusion-pay} multiplied by \(q\). This yields
\[
               (Ar^d-dq)B\le(A-dq)a .
\]
The volume ratio \(a/B\) is independent of the chart selected for each tip. Sum over all tips and apply \eqref{eq:lensbudget}. As \eqref{eq:scalar-exclusion} also forces \(Ar^d-dq>0\), the resulting inequality contradicts \(n\ge N\). Thus \(n<N\) whenever the two scalar tests hold.

The following exact rational substitutions satisfy those two tests; the computation is simply the evaluation of the two polynomials in \(r\) above. They prove Theorem~\ref{thm:finite-estimates}.
\[
\begin{array}{c|r|c|r}
 d&N&r&N-1\\\hline
 3&20&18/25&19\\
 4&50&13/20&49\\
 5&120&5/8&119\\
 6&278&121/200&277\\
 7&630&59/100&629\\
 8&1404&7/12&1403\\
 9&3090&23/40&3089\\
 10&6737&71/125&6736
\end{array}
\]

\section{A simultaneous flag of section widths}\label{sec:flag}
A single direction selected to optimize one projection does not control the cost of serving hubs in all the quotient spaces. We construct one flag for which every level has an explicit bound, with a possibly large common width parameter. We will compensate for that parameter by enlarging the volume of the useful hub sets.

\subsection{Mixed segment increments}
For a compact convex body \(C\) in a real \(d\)-dimensional vector space, let \(D_v\operatorname{vol}(C)=\operatorname{vol}(C+[0,v])-\operatorname{vol}(C)\), and define
\[
 W_j(v_1,\ldots,v_j)=D_{v_1}\cdots D_{v_j}\operatorname{vol}(K),
 \qquad 1\le j\le d,
\]
where \([0,v]\) is the line segment with those endpoints. These increments commute, since they are differences of commuting Minkowski translations. By Fubini along \(v\), a nonzero segment adds its length, in any chosen Euclidean volume coordinates, times the projection volume onto a complementary hyperplane. Iterating, if \(v_1,\ldots,v_j\) are independent, the mixed increment is a positive coordinate-dependent factor times the volume of the projection along their span, and otherwise it is zero. In particular the increment is nonnegative, and vanishes precisely when these directions are dependent. The same formula applies in a quotient (including the zero-dimensional quotient, where the nonempty point has volume one).

We use the additional fact that each remaining single slot, with all other slots fixed, defines a seminorm. For completeness, in the quotient by the other independent directions it is a positive multiple of \(D_z\operatorname{vol}(Q)\), where \(Q\) is the quotient body. The segment extrusion formula identifies this with the directional brightness of \(Q\), multiplied by the Euclidean norm of \(z\). To justify subadditivity without assuming smoothness, first take a full-dimensional polytope \(Q\). Orthogonal projection of its outward-facing facets gives
\[
 D_z\operatorname{vol}(Q)=\tfrac12\sum_F \operatorname{area}(F)|\langle z,n_F\rangle|,
\]
where \(n_F\) are outward unit normals. The right side is a seminorm. Approximate \(Q\) by polytopes in Hausdorff distance; both the body volumes and the volumes of their extrusions converge, giving the identity in the form of a limit of seminorms. If the other directions are dependent the increment is identically zero. Joint continuity follows from repeated finite differences of the continuous volume of Minkowski sums of compact convex bodies. These arguments require no regularity of the original norm ball.

\begin{lemma}\label{lem:flag-substitution}
There are independent \(v_1,\ldots,v_d\in K\) such that for all \(1\le i\le j\le d\) and \(y\in K\),
\[
 W_j(v_1,\ldots,v_{i-1},y,v_{i+1},\ldots,v_j)
       \le64j^4 W_j(v_1,\ldots,v_j).
\]
\end{lemma}
\begin{proof}
Set \(m_j=(d!)^2/j^2\), a positive integer. Maximize the positive product \(\prod_{j=1}^d W_j^{m_j}\) on \(K^d\); its maximum exists and is positive because independent choices are available. In particular all the displayed \(W_j\) at the maximizing tuple are positive. Keep the slots other than \(i\) fixed, put \(x=v_i\) and write \(F_\ell(z)\) for the resulting increment of level \(\ell\). For \(\ell<i\) it is constant; for \(\ell\ge i\) it is a seminorm.

A seminorm has, at each point, a linear functional attaining its value and dominated in absolute value by the seminorm, by Hahn--Banach. For all \(\ell\ne j\) choose a support at \(x\), and at the target \(j\) choose a support at \(y\). Normalize by \(F_\ell(x)>0\). Constants can be represented by the pair \((1,0)\). We obtain real pairs \((a_\ell,b_\ell)\) with \(a_\ell=1\) for \(\ell\ne j\), \(b_j=F_j(y)/F_j(x)\), and, by the maximal product applied to \((s x+t y)/(|s|+|t|)\in K\),
\[
 \left|\prod_\ell(a_\ell s+b_\ell t)^{m_\ell}\right|
 \le (|s|+|t|)^M,\qquad M=\sum_\ell m_\ell .
\]
The inequality also holds for complex pairs \((s,t)\) with a common complex phase, by homogeneity. Consider the polynomial
\[
 P(z)=\prod_\ell \bigl(a_\ell z^2+i b_\ell(1-z)^2\bigr)^{m_\ell}.
\]
On the boundary of the bounded planar region
\(\{z:|\operatorname{Im}z|\le\operatorname{Re}z-|z|^2\}\),
the two numbers \(z^2\) and \(i(1-z)^2\) have a common phase up to a real sign, and their absolute values sum to at most one. Indeed for \(z=a+ib\ne0\), the boundary equation \(|b|=a-|z|^2\) gives \((1-z)/z=(a-|z|^2-ib)/|z|^2\), whose real and imaginary parts have equal absolute value. Its square is purely imaginary, so \(i(1-z)^2/z^2\) is real. Also
\(|z|^2+|1-z|^2=1-2|b|\). The points where one number vanishes follow directly. Hence \(|P|\le1\) on the boundary and throughout the region by the maximum modulus principle. In particular \(|P(t)|\le1\) for every real \(t\in[0,1]\).

Choose \(u=j^{-2}\), \(t=1/(1+u)\). The real and imaginary parts of each factor give lower bounds \(t^2\) for \(\ell\ne j\) and \(|b_j|(1-t)^2\) for \(\ell=j\). Therefore
\[
 (|b_j|u^2)^{m_j}t^{2M}\le1.
\]
Since \(\sum_{\ell=1}^d\ell^{-2}\le2\), we have \(M\le2j^2m_j\) and
\[
 |b_j|u^2\le(1+u)^{2M/m_j}\le e^4<64.
\]
The lemma follows.
\end{proof}

\subsection{Windows and the width parameter}
Let \(V_k=\operatorname{span}(v_1,\ldots,v_k)\). For every slot \(i\le k\), quotient by the span of the other \(k-1\) vectors and choose coordinates so that the remaining \(v_i\) projects to the last coordinate vector. Denote this quotient map by \(p_{ki}\), its compact body by \(C_{ki}\), and its projection along that last axis by \(P_{ki}\). The mean chord width, in these axis units, is
\[
 w_{ki}=\frac{\operatorname{vol} C_{ki}}{\operatorname{vol} P_{ki}},\qquad
 q_k=\sum_{i=1}^k w_{ki},\qquad
 b_{ki}(u)=\frac{D_{p_{ki}u}\operatorname{vol}(C_{ki})}{\operatorname{vol}(C_{ki})}.
\]
All these denominators are positive. The successive extrusion formula cancels the common scale factor on taking ratios, giving
\begin{equation}\label{eq:width-brightness}
 w_{ki}b_{ki}(u)W_k(v)=W_k(v_1,\ldots,v_{i-1},u,v_{i+1},\ldots,v_k).
\end{equation}
The first-level width satisfies \(dq_1\ge2\). To see this, for each \(v\in K\) the extrusion \(K+[0,tv]\) is contained in \(tv/2+(1+t/2)K\); comparing volume and letting \(t\downarrow0\) gives \(D_v\operatorname{vol}(K)\le(d/2)\operatorname{vol}(K)\).

For any slot choose \(u\in K\) whose image is a boundary point of the quotient norm ball. Every chord parallel to this direction has coordinate length at most two in axis units, so Fubini bounds the quotient volume by twice the projected area. Extruding by that direction adds exactly the projected area. Thus \(b_{ki}(u)\ge1/2\). Define
\[
 L=\max_{1\le k\le d}\frac{d q_k}{k^8}\ge2.
\]
Choose a maximizing level \(k_0\) and a slot with \(w_{k_0 i}\ge q_{k_0}/k_0\). Let \(s=Lk_0^3/(1024d)\). By \eqref{eq:width-brightness} and Lemma~\ref{lem:flag-substitution},
\[
 s b_{k_0 i}(u)\le\frac{Lk_0^3}{1024d}\,\frac{64k_0^5}{q_{k_0}}=\frac1{16}\quad(u\in K).
\]
In particular \(s\le1/8\), and the quotient-body lens \(C_{k_0 i}\cap(C_{k_0 i}+s p_{k_0 i}u)\) has volume at least \(15/16\) of the quotient body, by the union--extrusion comparison used in \eqref{eq:lens-lower}. We record also \(q_k\le Lk^8/d\), simultaneously at every level.

\section{Fibre measures and width moments}\label{sec:moment}
For the rest of the proof assume \(d\ge4\), and let \(\mu\) be normalized volume on \(K\). At level \(k\), choose any projection onto a complement of \(V_k\) and let \(\nu_k\) denote normalized volume on the resulting projected body, viewed on the ambient space through an arbitrary linear section. A cylinder is a Borel set invariant under addition of \(V_k\). Write \(A_k\) for the actual \(k\)-volume of the fibre over a projected point, with an arbitrary fixed volume normalization, and \(a_k=\int A_k\,d\nu_k>0\). By a product-coordinate change and Fubini, for every cylinder \(J\),
\begin{equation}\label{eq:cylinderlaw}
         a_k\mu(J)=\int_J A_k\,d\nu_k .
\end{equation}
The same holds for integrals of nonnegative Borel cylinder functions, by applying the identity to their level sets. It need not hold on a general set not invariant under the fibre subspace.

Let \(D_k(x)\) be the sum of the \(k\) coordinate-chord widths in the windows constructed above. All the window base projections have kernel \(V_k\), hence are related by invertible maps on the quotient; normalized base volume is preserved. It follows that \(\int D_k\,d\nu_k=q_k\). For \(x,y\in K\) with \(x-y\in V_k\), write \(x-y=\sum_i c_i v_i\). The \(i\)-th window retains exactly the coordinate \(c_i\), and therefore \(|c_i|\) is at most its chord width. Since \(v_i\in K\),
\begin{equation}\label{eq:diam-width}
                     \|x-y\|\le D_k(x).
\end{equation}
Convexity of the body implies that chord width is concave on the base; the upper endpoint is concave and the lower endpoint convex. The section-root function \(h_k=A_k^{1/k}\) is concave by the Brunn--Minkowski inequality on fibres. It follows, by Brunn--Minkowski on their superlevel sets, that the tails of these nonnegative bounded functions are midpoint log-concave with respect to \(\nu_k\).

We give the probability estimates explicitly. For a nonnegative function \(h\) on a probability space write \(F(t)=\Pr(h\ge t)\). Assume \(F((s+t)/2)^2\ge F(s)F(t)\); also \(F(0)=1\). If \(F(t_0)\le1/2\), then \(F(mt_0)\le2^{-m}\) for integral \(m\ge0\): the ratios between successive nonzero tail values are nonincreasing by the midpoint inequality (once a value is zero all later ones vanish).
For \(A=h^k\), \(a=\mathbb E A>0\), \(b=\mathbb E\sqrt A\), denote \(t=\mathbb E A^{3/2}\). The layer-cake formula and the midpoint inequality give
\begin{align}
 a&\le 2^k b^2,\label{eq:rootmoment}\\
 \mathbb E(A\,\mathbf1_E)&\le 2^k a\sqrt{\Pr(E)}.\label{eq:rarearea}
\end{align}
For the first, take two independent copies of \(h\). The event \(h^k\ge r^k\) has probability \(F(r)\le F(r/2)^2\), which is at most the probability of \(2^k\sqrt{A_1A_2}\ge r^k\). Integrate in \(r^k\). For the second, \(\Pr(E\cap\{h\ge r\})\le\min(\Pr(E),F(r))\le\sqrt{\Pr(E)}F(r/2)\); integrate.

A second moment pairing, slightly sharper than separate crude moment bounds, is
\begin{equation}\label{eq:pairedmoment}
 t b\le12 k (3\sqrt3/4)^k a^2.
\end{equation}
The weighted arithmetic--geometric mean inequality gives
\((h_1^3 h_2)^{k/2}\le C^k((h_1+h_2)/2)^{2k}\) for \(C=3\sqrt3/4\).
If the left hand side is at least \(C^k(1+1/(2k))^{2k}r^{2k}\), then \((h_1+h_2)/2\ge(1+1/(2k))r\). The latter set is covered by \(2k+1\) rectangles
\[
 \{h_1\ge i r/k\}\times\{h_2\ge(2k-i)r/k\},\quad i=0,\ldots,2k.
\]
Indeed if \(h_1\ge2r\) take \(i=2k\); otherwise take the integer part of \(kh_1/r\), leaving sufficient slack by the extra \(r/k\). Each rectangle has probability at most \(F(r)^2\) by midpoint log-concavity; this square is bounded by the probability \(h_1^k h_2^k\ge r^{2k}\). Integrate the tail comparison to get \(t b\le(2k+1) C^k(1+1/(2k))^{2k}a^2\le12k C^k a^2\).

Apply the median-tail bound to \(D_k\) under \(\nu_k\) with \(t_0=2q_k\) by Markov's inequality, then \eqref{eq:rarearea} to \(A_k\). Using \eqref{eq:cylinderlaw} we obtain
\begin{equation}\label{eq:ambientwidthtail}
              \mu\{D_k\ge4m q_k\}\le2^{k-m}\qquad(m\ge0).
\end{equation}
For \(k=1\) integrate this bound in bands of width \(8q_1\) after the first \(16q_1\) to obtain \(\int D_1\,d\mu\le32q_1\).

In the nested flag, a superlevel set \(E\) of \(D_{k+1}\) is also a cylinder at level \(k\). At level \(k\), abbreviate \(A=A_k, a=a_k, b=\int\sqrt A\,d\nu_k\), and put \(E_j=\{D_{k+1}\ge(16(k+1)+8j)q_{k+1}\}\). Equation \eqref{eq:ambientwidthtail} gives \(\int_{E_j}A\,d\nu_k=a\mu(E_j)\le a2^{-k-2j}\). By \eqref{eq:rootmoment} this is at most \((b2^{-j})^2\). The pointwise inequality \(\sqrt A\mathbf1_{E_j}\le b2^{-j}+(b2^{-j})^{-1}A\mathbf1_{E_j}\) then yields, by integration and summation of the bands,
\begin{equation}\label{eq:adjacent}
 \int \sqrt A D_{k+1}\,d\nu_k\le32(k+1)q_{k+1}b .
\end{equation}
For \(k=d\) use the artificial top value \(D_{d+1}=q_{d+1}=4\), so this bound is direct and \(q_{d+1}\le L(d+1)^8/d\). No comparison of the distributions on different bases by independence is used.

\section{Compensating for large widths with a common net}\label{sec:net}
In the proof below set \(\tau=1/d\). If \(L\le2^{17}\), put \(s=0\), \(\alpha=1/4\), and \(W=\{0\}\). Otherwise retain the chosen level \(k_0\), its slot, and \(s=Lk_0^3/(1024d)\) from Section~\ref{sec:flag}, and put
\[
 \alpha=\frac1{8(8k_0)^{k_0}} .
\]
In both cases use \(c=(1-2/d)/(2-s)\), so \(0<c\le8/15\). We will need a single finite net \(W\) of translations such that every unit tip \(u\) has at least \(3\alpha\) of the volume of \(K\) on which there is a vector \(w\) with
\begin{equation}\label{eq:supply}
       \|x-su-w\|\le1,\qquad \|w-a'\|\le\tau
       \quad\text{for some }a'\in W.
\end{equation}
All net points will have norm at most three. The small-width case is immediate with \(w=0\).

For the large-width case the quotient lens for \(u\) has relative base volume at least \(15/16\). Its kernel has dimension \(r=k_0-1\), rather than the entire flag dimension \(k_0\). We explain why its lift to the original ball has \(\mu\)-mass at least \(4\alpha\). If \(r=0\) this is immediate. For \(r>0\), in the fibre coordinates of this quotient use the root density \(h=A^{1/r}\) and base probability \(\nu\). With \(a=\int A\,d\nu\), let \(t=a^{1/r}/(8(r+1))\). We claim \(\nu\{h\ge t\}>1/2\). Otherwise the median-tail estimate gives \(\nu\{h\ge4rt\}\le2^{-4r}\). Equation \eqref{eq:rarearea} bounds the integral of \(A\) over that set by \(a/2^r\le a/2\), while on its complement \(A<(4rt)^r<a/2\). This contradicts \(\int A=a\). A set of base probability at least \(15/16\) therefore intersects \(\{h\ge t\}\) in probability at least \(1/4\) and has \(A\)-mass at least \(a/[4(8k_0)^{k_0-1}]\ge4\alpha a\). By Fubini this proves the claim about the lifted lens.

Each point \(x\) of this compact lift has a quotient-matching witness \(w\) in the omitted-slot kernel, with \(x-su-w\in K\) and \(\|w\|\le2+s\), by the definition of the quotient lens. We can require a much smaller radius outside a small exceptional set. Write \(m=\lfloor16Lk_0^3\rfloor\). The set
\[
 \{x\in K:D_{k_0}(x/(1+s))\ge4m q_{k_0}\}
\]
has \(\mu\)-mass at most \((1+s)^d2^{k_0-m}\) by \eqref{eq:ambientwidthtail} and change of scale. This is at most \(\alpha\): indeed \(m\ge8Lk_0^3\), \(ds=Lk_0^3/1024\), and \(L\ge2^{17}\); taking logarithms and using \(\log k_0\le k_0\) verifies
\[
 ds+(k_0-m)\log2\le-\log8-k_0\log(8k_0).
\]
Outside that set both \(x/(1+s)\) and \((x-w)/(1+s)\) lie in \(K\), and their difference lies in \(V_{k_0}\). The diameter bound \eqref{eq:diam-width} gives
\[
 \|w\|\le(1+s)4m q_{k_0}\le128L^2 k_0^{11}/d .
\]
Use a maximal \(\tau\)-separated set in the omitted-slot kernel intersected with the ball of radius \(\min(3,128L^2k_0^{11}/d)\). The disjoint open balls of radius \(\tau/2\) about its net points fit in the ball whose radius is larger by \(\tau/2\). In this kernel of dimension \(k_0-1\) the usual volume estimate gives a finite \(\tau\)-net, with
\[
 |W|\le (1+256L^2 k_0^{11})^{k_0}.
\]
The dimension-zero case consists of one point. This completes \eqref{eq:supply} simultaneously for all tips with a common net depending on the ball and flag, not on the tip.

\subsection{Trimming high-density fibres}
At each level \(k\) use abbreviations \(A=A_k\), \(a=a_k\), \(t_k=\int A_k^{3/2}\,d\nu_k\), and remove from \(K\) the cylinder where
\[
                  \sqrt{A_k}>4k^2t_k/(\alpha a_k).
\]
By \eqref{eq:cylinderlaw} its \(\mu\)-mass is at most \(\alpha/(4k^2)\). The common remainder \(R_0\) thus omits at most \(\alpha/2\) of \(K\). For each tip and each net point put
\[
 F_i(x)=(1-c)u_i+cx,\qquad
 B_i(a')=F_i(R_0)\cap\{z:g_i(z-ca')\ge\tau\}.
\]
These are Borel subsets of \(K\). For a supplied witness in \eqref{eq:supply} let \(z=F_i(x)\). Writing
\[
 u_i-(z-ca')/2 =
 \tfrac{1+c-cs}{2}u_i
 -\tfrac c2(x-su_i-w)-\tfrac c2(w-a')
\]
shows that its norm is at most \((1+c(2-s)+c\tau)/2\le1-\tau/2\). Hence \(g_i(z-ca')\ge\tau\). The homothety \(F_i\) multiplies volume by \(c^d\); by the union bound and the supply event after trimming,
\begin{equation}\label{eq:capmass}
           \sum_{a'\in W}\mu(B_i(a'))\ge\alpha c^d.
\end{equation}

For a fixed \(B=B_i(a')\) and a cylinder \(J\) at level \(k\), first
\(a\mu(B\cap J)\le\int_J A\,d\nu_k\).
Secondly \(B\cap J\) is carried back by \(F_i\) into \(R_0\cap F_i^{-1}J\). The preimage \(F_i^{-1}J\) is a cylinder and the retained density there is at most \((4k^2t_k/(\alpha a))^2\). On the projected body, the affine map induced by \(F_i\) is a homothety of ratio \(c\) from that body into itself, so
\(c^d\nu_k(F_i^{-1}J)\le c^k\nu_k(J)\).
Applying \eqref{eq:cylinderlaw} only to cylinders, this proves a second bound
\[
    a\mu(B\cap J)\le T_k^2\nu_k(J),\qquad
    T_k=4 k^2 c^{k/2}t_k/(\alpha a).
\]
Splitting \(J\) below and above \(\sqrt A=T_k\) and using the first bound below and the second above gives
\begin{equation}\label{eq:bill}
              a\mu(B_i(a')\cap J)\le T_k\int_J\sqrt A\,d\nu_k.
\end{equation}

\section{A shared budget through the flag}\label{sec:roster}
Fix a net point \(a'\), suppress it in the notation \(B_i\), and put \(f_k=(k+2)/(k+1)\). At the top start with every index available in the roster. If a finite network through \(x\in K\) of length \(\ell\) meets the sets \(B_i\) for each \(i\in I\), translate that network by \(-ca'\) and join \(x-ca'\) to zero at cost at most four. By \eqref{eq:hubgain}, \(\tau|I|\le4+\ell\). Since \(D_{d+1}=4\) and \(f_d\ge1\), this is the top case of the following maintained assertion. At the start of level \(k\), the current roster \(S(x)\subseteq[n]\) depends only on the coset of \(V_k\), and for every \(x\in K\), each subset \(I\subseteq S(x)\) served by a network through \(x\) of length \(\ell\) satisfies
\begin{equation}\label{eq:rosterbudget}
                  \tau |I|\le f_k(D_{k+1}(x)+\ell).
\end{equation}

Call a subset \(I\subseteq[n]\) cheap at \(y\) if, for every \(\varepsilon>0\), there is a finite network through \(y\) meeting every \(B_i\) for \(i\in I\), of length \(\ell\) with \(f_{k-1}\ell\le\tau|I|+\varepsilon\). For fixed \(I\) its cheap-origin set is closed: connect a nearby cheap origin to the limit point by one edge of arbitrarily small length, and use a smaller tolerance in the original network. Its intersection with \(K\) is compact; adding the closed subspace \(V_k\) yields a closed cylinder because compact plus closed is closed. Thus which subsets have a cheap origin somewhere in the section is determined by a finite Borel table, constant on sections. Choose a feasible subset \(P(x)\subseteq S(x)\) of maximum cardinality, with ties settled in a fixed order. If a section misses \(K\), the empty choice is allowed. The choice is Borel and cylinder-valued; no measurability of the cheap network or cheap origin is needed.

For a section meeting \(K\), at a witnessing cheap origin \(y\) the roster is the same and \(D_{k+1}(y)=D_{k+1}(x)\), since \(V_k\subset V_{k+1}\). Apply \eqref{eq:rosterbudget} and use networks of arbitrarily small tolerance in the cheap condition. Letting that tolerance tend to zero gives
\[
   \tau |P(x)|\le f_k D_{k+1}(x)
                    +\frac{f_k}{f_{k-1}}\tau |P(x)|.
\]
Since \(1-f_k/f_{k-1}=1/(k+1)^2\),
\begin{equation}\label{eq:paidroster}
            \tau|P(x)|\le2(k+1)^2D_{k+1}(x).
\end{equation}
The complement \(S(x)\setminus P(x)\) inherits \eqref{eq:rosterbudget} with \(k-1\) in place of \(k\). Otherwise there is a set \(J\) of remaining indices, served through \(x\in K\) by a network of length \(\ell\), with \(\tau|J|>f_{k-1}(D_k(x)+\ell)\). Join that network to an arbitrarily cheap network serving \(P(x)\) through \(y\) in the same section. The connector costs at most \(D_k(x)\) by \eqref{eq:diam-width}. Their disjoint index sets give a larger cheap subset \(P(x)\cup J\), contradicting maximality. The margin of the violated inequality is strict, so the argument works with arbitrarily small tolerance instead of requiring attained infima. The new roster is constant on cosets of \(V_{k-1}\subseteq V_k\). This completes the recursion.

Let \(e_k\) be the contribution \(\tau\sum_i\mu(B_i\cap\{i\in P(x)\})\) assigned at level \(k\). Each selection event is a cylinder, so \eqref{eq:bill} and \eqref{eq:paidroster} give
\[
 e_k a\le
 T_k\int\sqrt A\,\tau |P(x)|\,d\nu_k
 \le2(k+1)^2 T_k\int\sqrt A D_{k+1}\,d\nu_k .
\]
Equation \eqref{eq:adjacent} then bounds the last integral by \(32(k+1)q_{k+1}b\), and \eqref{eq:pairedmoment} bounds \(t_k b\). With \(T_k=4k^2c^{k/2}t_k/(\alpha a)\), \(q_{k+1}\le L(k+1)^8/d\), and \(\sqrt c\,(3\sqrt3/4)\le19/20\), we obtain, for \(k\ge1\),
\[
 e_k\le\frac{3072 L}{d\alpha}(k+1)^{14}(19/20)^k .
\]
Indeed the constant comes from \(2\cdot4\cdot32\cdot12=3072\), and \(k^3(k+1)^3(k+1)^8\le(k+1)^{14}\). At level zero, any residual set of indices whose \(B_i\) contain \(x\) can be served through \(x\) at zero cost. The bottom roster budget gives \(e_0\le2\int D_1\,d\mu\le64L/d\). Every index at every point of \(B_i\) is counted at exactly one step or the final residue. Hence
\[
 \tau\sum_i\mu(B_i)=\sum_{k=0}^d e_k
 \le \frac{3072 L}{d\alpha}\sum_{k=0}^d(k+1)^{14}(19/20)^k
 \le\frac{2^{115} L}{d\alpha}.
\]
For the last inequality use \((k+1)^{14}\le14!\binom{k+14}{14}\) and the geometric generating function of these binomial coefficients, giving \(14!20^{15}\) for an upper bound on the sum. The exact integer comparison is \(3072\cdot14!\cdot20^{15}<2^{115}\).

\subsection{Finishing the sharp-order estimate}
Sum the fixed-net-point inequality over \(a'\in W\) and use \eqref{eq:capmass}. Since \(\tau=1/d\), this yields
\begin{equation}\label{eq:last}
                 n c^d\le 2^{115}|W| L/\alpha^2.
\end{equation}
If \(L\le2^{17}\) then \(|W|=1\), \(\alpha=1/4\) and \(2c=1-2/d\). For \(d\ge4\), \(d\log(1-2/d)\ge-4\), so \((2c)^d\ge e^{-4}>2^{-6}\). Substitution gives \(n\le2^{142}2^d\).

Otherwise write \(k=k_0\) and \(s=Lk^3/(1024d)\). The elementary bounds \(\log(1-z)\ge-2z\) for \(z\in[0,1/2]\) and \(-\log(1-z)\ge z\) give
\[
 \log((2c)^d)=d\log(1-2/d)-d\log(1-s/2)
           \ge-4+Lk^3/2048.
\]
Moreover the bound on \(|W|\) and definition of \(\alpha\) imply
\[
  \log(|W|L/\alpha^2)\le k(14+3\log L+13\log k).
\]
For \(L\ge2^{17},k\ge1\), this is at most \(Lk^3/2048\): use \(\log L\le11+L/2^{17}\), \(\log k\le k\), and
\[
 47+3L/2^{17}+13k\le Lk^2/2048
\]
(the right side is bounded below using \(L\ge2^{17}\), then the inequality follows from \(k\ge1\)). Thus the enlarged cap volume absorbs the net and density loss, and \eqref{eq:last} actually gives \(n\le2^{115}e^4 2^d<2^{142}2^d\). Dimensions less than four follow from the one-hub bound.

Finally the maximum-norm space has a star through the \(2^d\) vertices of its unit cube. The cube corners have mutual distances two; any finite connected competitor must pay at least one unit of length in each disjoint open unit ball about a corner, by following a path to another corner, so has length at least \(2^d\). The cube star attains the lower bound with centre optional. For \(d\ge2\) that centre has degree at least four; in dimension one it is a permitted subdivision. Every possible degree is a nonnegative integer bounded by the universal upper bound, and the nonempty collection has an attained greatest integer, both for free centres and for arbitrary vertices. This proves Theorem~\ref{thm:global-order}.

\section{A directed test for free stars in general norms}\label{sec:propagation}
The argument leading to Theorem~\ref{thm:global-order} does not assume that finding a single cheap replacement around each hub decides free-centre optimality. We record a distinct necessary condition that captures one way to propagate a saving. This is useful when testing attempts to strengthen the general constant.

Let \(U\) be a finite set of distinct nonzero tips of a shortest star with optional centre zero. Draw a directed arrow \(a\to b\) between distinct tips if \(\|b-ta\|\le\|b\|\) for some \(0<t\le1\). A subset \(J\subseteq U\) generates \(U\) if every tip can be reached by following arrows from a tip in \(J\).
\begin{proposition}\label{prop:generating}
Every generating substar of a globally shortest free star is itself globally shortest with optional centre. In particular a tip may be omitted whenever a distinct retained tip has an arrow into it. If two distinct unit tips together generate the whole star, their distance is two.
\end{proposition}
\begin{proof}
Suppose a network on \(J\) saves a positive amount \(\epsilon\) compared to its substar. If \(a\in J\) has an arrow to \(b\notin J\) with parameter \(t\), scale this competing network by \(t\) and join each old tip to its scaled copy. These segments have lengths \((1-t)\|u\|\), so the new length is at most \(\sum_{u\in J}\|u\|-t\epsilon\). Attach the new tip \(b\) to the scaled tip \(ta\) at cost at most \(\|b\|\). The enlarged competitor still has a strict saving. Iterating over the finite directed reachability relation contradicts global minimality on \(U\). For the one-deletion claim the retained set generates the omitted tip by the specified arrow; for two distinct generating unit tips, a segment of length less than two would be a strict saving on that substar, and their distance is at most two by the triangle inequality.
\end{proof}
For an arbitrary nonterminal of a shortest network, its incident star is shortest with centre optional by local replacement, as in Lemma~\ref{lem:local}. If a competitor shortened the normalized unit star, scale it by the minimum original spoke length and append the residual portions of every spoke. This reconnects the incident neighbours without requiring the centre and gives a strict saving. Hence the normalized free star is shortest in the original norm. For unit tips a sufficient arrow test uses only their symmetric convex hull: requiring \(b-ta\in\operatorname{conv}(U\cup(-U))\) implies the norm inequality, because the hull is contained in the unit ball. In a real normed space of dimension \(d\), if more than \(2^d\) unit tips occur at a nonterminal, some two unit tips have distance strictly less than two (otherwise their disjoint open unit balls are contained in the ball of radius two, contradicting its volume). In the actual globally shortest normalized free star, no such pair can generate the entire star under the hull arrow test. This is not a sufficient condition for shortestness, nor an upper bound of \(2^d\). It also does not imply that arbitrary substars with optional centre are shortest.

\section{Formal verification}
The accompanying Lean 4 project proves the actual norm laws on real coordinate vectors, the shortest-network lower bounds via cuts, and the exact extrema and spectra. The primary statements are listed below; names are in the \texttt{Morgan} namespace.
\begin{center}
\begin{tabular}{ll}
\textbf{Statement} & \textbf{Formal declaration}\\
\hline
Negation of Morgan's bound & \texttt{not\_morgan}\\
Dimensions four and six & \texttt{not\_morgan\_four}, \texttt{not\_morgan\_six}\\
Arbitrary placed competitors & \texttt{all\_placed\_graphs\_17}\\
Exact star maxima & \texttt{oscillation\_exact}\\
Arbitrary incident vertices & \texttt{Minimal.local\_optimal}\\
Degree spectra & \texttt{free\_spectrum}, \texttt{terminal\_spectrum}\\
Directed criterion & \texttt{Signed.free\_iff}, \texttt{Signed.required\_iff}\\
Two-way replacement & \texttt{Signed.replacement\_iff}
\end{tabular}
\end{center}
In particular the nonterminal condition is explicit, and the competitor quantifier is over arbitrary finite placed edges, not a finite list of selected topologies.

The integrated project proves the arbitrary-norm results for actual globally minimal networks, with unrestricted competing placements and topology. Its key new declarations are:
\begin{center}
\begin{tabular}{ll}
\textbf{Statement} & \textbf{Formal declaration}\\
\hline
Arbitrary-norm upper bound & \texttt{Bridge.order\_bound}\\
Explicit norm axioms & \texttt{Bridge.gauge\_order}\\
Attained universal nonterminal maximum & \texttt{Bridge.unrestricted\_maximum}\\
Finite-scale exclusion & \texttt{Extrusion.vertex\_exclusion}\\
Ceilings in dimensions four and six & \texttt{Extrusion.four}, \texttt{Extrusion.six}\\
Other six numerical ceilings & \texttt{Bridge.dim3}, \texttt{Bridge.dim5}, etc.\\
Generating substar criterion & \texttt{Reach.generating\_free}\\
Hull arrow obstruction above the cube & \texttt{Reach.vertex\_above\_cube}
\end{tabular}
\end{center}
The first general-norm declaration constructs the required geometric data, with no assumed flag, cap, volume, or optimization inputs. The universal maximum declaration additionally quantifies over arbitrary real finite-dimensional normed spaces and identifies an attained coordinate-model nonterminal degree.

The archived project pins Lean 4.19.0 and the exact Mathlib revision. In a fresh Linux environment the 119 project modules were independently built, 31 named axiom reports checked, and 1,720 project constants (1,184 theorem constants) rechecked through the Lean kernel. The propagation supplement adds eight named reports and eleven constants (nine theorem constants), all independently replayed. Both logs match the producer logs byte for byte. Every reported axiom is among \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. Only the pinned public dependency cache, not project objects, was reused. The original shorter proof replay remains available with the \href{https://doi.org/10.5281/zenodo.25670680}{initial Zenodo version}. No unverified numerical certificate is required.

\section{Concluding Remarks}
The oscillation-norm counterexamples distinguish a required centre from a free one. The free maximum is smaller than the known all-vertex maximum by exactly $\lfloor(d+2)/2\rfloor$. The connected directed-cut criterion exposes the missing condition in a purely local rectangle test: the separate choices must be realisable on the same network. For binary rays this leads to an exact extremal count.

Our general-norm argument shows that connected costs of shared hubs also matter to the upper bound: they allow us to remove the growing dimension factor and prove sharp exponential order. The multiplier $2^{142}$ is not optimized. The exact global maxima, including in dimensions four and six, and the separate all-vertex question of Cie\'slik remain open. Morgan's historical formulation is taken from the published restatements in \cite{Swanepoel06,Swanepoel18}, since the cited original pages were not retrieved. We claim neither exact unrestricted sharpness nor uniqueness of the free extremisers.

\backmattersection{Competing interests}
\nocompetinginterests

\backmattersection{Funding}
\nofunding

\backmattersection{Data and code availability}
The support archive contains the complete Lean 4 projects, pins, replay instructions, independent receipts and third-party notices. The initial version is \href{https://doi.org/10.5281/zenodo.25670680}{Zenodo record 25670680}. No external dataset is required.

\backmattersection{Use of AI tools}
The author used agentic AI tools developed by OpenAI to carry out their research strategy and assist with proof development, Lean formalisation and manuscript preparation. The author takes full responsibility for the content.

\end{document}